\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[hidelinks]{hyperref}

\title{An explicit order-10 Latin square with determinant\texorpdfstring{\\$36\,990\,043\,200$}{ 36,990,043,200}}
\author{AI-assisted computational note\\Submitting contributor: Aleksandr Gaifi}
\date{11 December 2026}
\begin{document}
\maketitle
\begin{abstract}
An explicit Latin square on the symbols $1,\ldots,10$ gives a lower bound of $36\,990\,043\,200$ for the maximum absolute determinant at order ten. Relative to the example recorded in OEIS A309985 on 6 August 2026, the increase is approximately $0.351147\%$. We give the matrix and a reproducible integer determinant certificate. A separate elementary argument using the integer Gram matrix gives an upper bound of $37\,160\,294\,985$. Neither optimality nor novelty of the upper estimate is claimed. This note is intended for independent mathematical scrutiny, not as a claim of peer review.
\end{abstract}
\section{Construction and exact certificate}
Let $M(n)$ denote the maximum absolute determinant of an $n\times n$ Latin square with entries $1,\ldots,n$. The following matrix has each row and column a permutation of $1,\ldots,10$:
\[
A=\begin{pmatrix}
5&6&4&3&8&9&1&2&7&10\\
8&4&9&1&7&3&6&5&10&2\\
9&2&5&10&3&8&7&1&6&4\\
10&9&3&6&2&1&4&7&5&8\\
1&10&2&7&6&5&8&4&9&3\\
3&5&8&2&1&7&10&6&4&9\\
6&8&7&5&4&10&2&9&3&1\\
2&1&6&9&5&4&3&10&8&7\\
7&3&1&4&10&6&9&8&2&5\\
4&7&10&8&9&2&5&3&1&6
\end{pmatrix}.
\]
Fraction-free elimination (Bareiss \cite{bareiss}) updates the trailing entries by
\[
b_{ij}\leftarrow\frac{b_{kk}b_{ij}-b_{ik}b_{kj}}{p},\qquad i,j>k,
\]
where $p=1$ initially and subsequently is the preceding pivot. There are no zero pivots and no row interchanges. The exact pivots, including the final determinant, are
\begin{center}
\begin{tabular}{rrrrr}\toprule
$5$&$-28$&$176$&$-1534$&$24232$\\
$395096$&$-2361468$&$-10878120$&$209226564$&$36990043200$\\\bottomrule
\end{tabular}
\end{center}
Consequently $M(10)\ge 36\,990\,043\,200$. The lower bound reported in \cite{oeis} on 6 August 2026 is $36\,860\,608\,125$; the difference is $129\,435\,075$. A separate verifier using subset dynamic programming and rational elimination is available with the original deposit \cite{deposit}.

\section{A Gram-matrix upper estimate}
Set $G=AA^T$ for an arbitrary order-ten Latin square. Every row and column sums to $55$, and every row has squared norm $385$. Thus $G\mathbf{1}=3025\mathbf{1}$ and $\operatorname{tr}G=3850$. The nine remaining eigenvalues $\lambda_i$ are nonnegative and sum to $825$. Writing $\mu=275/3$, AM--GM gives
\[
\det(A)^2\le B:=55^2\mu^9.
\]
Moreover $55$ is an eigenvalue of the integer matrix $A$. Its monic characteristic polynomial is divisible by $x-55$ in $\mathbb Z[x]$, so $55$ divides $\det A$.

For a refined estimate it suffices to consider $|\det A|\ge D=36\,990\,043\,200$. Set $x_i=\lambda_i/\mu>0$. Then $\sum_i x_i=9$ and $\prod_i x_i\ge D^2/B$. For any $x_i=x$, AM--GM on the other eight gives $\prod_i x_i\le f(x):=x((9-x)/8)^8$. The function $f$ decreases for $1\le x\le9$. Exact rational comparison gives
\[
f(23/20)=\frac{8490339475187887223}{8589934592000000000}
<\frac{D^2}{B}=\frac{356119358068694495232}{359794264373779296875}.
\]
Thus each $x_i<23/20$.

Define $E=G-293J-92I$, where $J$ is the all-ones matrix. It has integer entries, zero diagonal, and row sum $3$. For integer $m$, $m^2\ge m$, so $\operatorname{tr}(E^2)=\sum_{ij}E_{ij}^2\ge30$. On the all-ones vector the eigenvalue is $3$; on its orthogonal complement the eigenvalues are $\lambda_i-92$. Expanding their squares, using $\sum\lambda_i=825$, gives
\[
\sum_i(\lambda_i-\mu)^2=\operatorname{tr}(E^2)-10\ge20.
\]
For $x>0$,
\[
x-1-\log x=(x-1)^2\int_0^1\frac{t}{1+(x-1)t}\,dt.
\]
For $x\le23/20$ the integral is bounded below by its value at $x=23/20$. For $u=3/20$ use the identity $1/(1+y)=1-y+y^2-y^3+y^4/(1+y)$ with $y=ut$ to obtain the rational lower estimate
\[
c=\frac12-\frac u3+\frac{u^2}4-\frac{u^3}5=\frac{9099}{20000}.
\]
Summing over $i$, using $\sum(x_i-1)=0$ and the variance inequality, yields
\[
\prod_i x_i\le\exp(-20c/\mu^2)\le\frac1{1+20c/\mu^2}.
\]
The second inequality follows from $e^t\ge1+t$ for $t\ge0$. Hence
\[
\det(A)^2\le \frac{B}{1+20c/\mu^2}
=\frac{2057713994022071361541748046875000}{1490138735553}.
\]
Taking the integer square root and rounding down to a multiple of $55$ proves
\[
\boxed{36\,990\,043\,200\le M(10)\le37\,160\,294\,985.}
\]
The bound applies also when $|\det A|<D$. The exact maximum is not established; the upper estimate is offered for scrutiny, without a claim of priority.

\section{Scope, provenance and reproduction}
The construction originated in a local computational search using Latin-preserving trades and exact arithmetic checks on retained candidates. The deposited matrix and executable verification files are linked in \cite{deposit}. They do not establish exhaustiveness of the search. This version recasts the same mathematical material in \LaTeX{} and does not constitute a new independent discovery. The research workflow, mathematical exposition, and text were substantially AI-generated or AI-assisted. The named contributor directed and authorized the project and dissemination; the extent of personal mathematical verification has not been established. No human verification, peer review, or formal proof-assistant verification is asserted. Independent review of the argument and more recent literature is welcome.


\begin{thebibliography}{9}
\bibitem{oeis} OEIS Foundation, \emph{A309985: Maximum absolute determinant of an $n\times n$ Latin square}, including the example by Arthur Queiroz M., 6 August 2026. \url{https://oeis.org/A309985}.
\bibitem{bareiss} E. H. Bareiss, Sylvester's identity and multistep integer-preserving Gaussian elimination, \emph{Mathematics of Computation} 22 (1968), 565--578. \url{https://doi.org/10.1090/S0025-5718-1968-0226829-0}.
\bibitem{deposit} A. Gaifi (deposit metadata), \emph{An Improved Lower Bound for the Maximum Determinant of Latin Squares of Order 10}, technical note, version 0.2, Zenodo, 10 December 2026. \url{https://doi.org/10.5281/zenodo.25070622}.
\end{thebibliography}
\end{document}